\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,linktoc=all]{hyperref}
\hypersetup{pdftitle={Sharp time scales for diagonal unitary designs from one Hamiltonian},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{question}{Question}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\eps}{\varepsilon}

\newcommand{\1}{\mathbf 1}
\DeclareMathOperator{\diag}{diag}

\newcommand{\go}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\thm}[1]{\go{#1}{Thm.}}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\title[Diagonal unitary designs from one Hamiltonian]{Sharp time scales for diagonal unitary designs\\ from one Hamiltonian}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{18 December 2026}

\begin{document}
\begin{abstract}
We construct a single diagonal Hamiltonian of bandwidth at most one in dimension $d$ whose shared random evolution time realizes diagonal unitary designs. For any fixed order budget $K$, the same spectrum works at every order $k\le K$. An interval of length $O_K(d^k\log(2/\eps))$ suffices for relative error $\eps$ on every positive record. Equality of the averaged channels holds for a different law on an interval of length $O_K(d^{2k})$. The powers of $d$ are optimal at fixed accuracy for spectra with distinct multiset sums through order $2k$. A Lucas construction keeps all higher orders nonresonant.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt
\tableofcontents

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.272\textwidth}>{\raggedright\arraybackslash}Xl@{}}
\toprule
\textsc{Hypotheses}&\textsc{Conclusion}&\textsc{Result / proof}\\
\midrule
One spectrum, $k\le K$ & Simultaneous moment spacings and optimal powers of dimension & \thm{main}\,\textperiodcentered\,\hyperref[pf:main]{p.~\pageref*{pf:main}}\\
Distinct sums at order $k$ & Relative comparison on all positive records, including adaptive branches & \thm{approx}\,\textperiodcentered\,\hyperref[pf:approx]{p.~\pageref*{pf:approx}}\\
Distinct sums at order $2k$ & Positive compactly supported density realizing the twirl & \thm{compact}\,\textperiodcentered\,\hyperref[pf:compact]{p.~\pageref*{pf:compact}}\\
Bandwidth at most one & Lower bounds from gaps and transform zeros & \thm{lower}\,\textperiodcentered\,\hyperref[pf:lower]{p.~\pageref*{pf:lower}}\\
\bottomrule
\end{tabularx}
\end{center}

\section{Time averages and phase averages}

Averaging over one period dephases a single transition. Several transitions can have incommensurate periods. If each experiment uses the same random time, the joint observations depend on differences between sums of energies.

We study a diagonal Hamiltonian $H=\diag(E_1,\ldots,E_d)$ with $d\ge2$ and write $U(s)=\exp(isH)$. The reference law draws independent uniform phases for all $d$ entries and reuses that draw. At order $k$ it acts by
\[
 \mathcal D_k(X)=\E[V^{\otimes k}X(V^\dagger)^{\otimes k}],
 \qquad V=\diag(z_1,\ldots,z_d).
\]
A time law realizes this diagonal-unitary design if replacing $V$ by $U(s)$ gives the same channel. Relative error $\eps$ means that the resulting channel lies between $(1-\eps)\mathcal D_k$ and $(1+\eps)\mathcal D_k$ in completely positive order. We measure a time window by the length of one interval containing the support of the law.

\begin{theorem}\label{main}
Fix an integer $K\ge1$. In every dimension $d\ge2$ there is a diagonal $H$ with spectrum in $[0,1]$ and distinct sums on different multisets of equal size, at every order. For this one $H$ and each $1\le k\le K$ the following hold.
\begin{enumerate}
\item For $0<\eps<1$ a time window of length $O_K(d^k\log(2/\eps))$ suffices for relative error $\eps$.
\item A window of length $O_K(d^{2k})$ suffices for equality with $\mathcal D_k$.
\end{enumerate}
Each law also works at smaller orders. For fixed $K,k$ and fixed $\eps$, the powers of $d$ are optimal among spectra of bandwidth at most one with distinct sums through order $2k$.
\end{theorem}

The upper bounds use a separate law for each desired order and accuracy. The result concerns duration. The law giving equality is described by a linear system on the frequency differences. Its size is part of the construction.

The connection between random evolution and spectral dephasing is developed by Boixo, Knill and Somma \cite{BKS}. For diagonal unitary designs and phase averages see Nakata, Koashi and Murao \cite{NKM} and Iosue, Mooney, Ehrenberg and Gorshkov \cite{IM}. We use a positive matrix estimate to retain relative control even after conditioning.

\section{A relative bound for all records}

Let $\Omega_k$ be the set of sums of $k$ energies, with repetition. When different multisets have different sums, $|\Omega_k|=N_k=\binom{d+k-1}{k}$. Let $\delta_k$ denote the smallest positive spacing. Write $\Pi_\omega$ for the projection onto tuples of energy $\omega$. For a law $P$ set
\[
 \widehat P(u)=\int e^{isu}\,dP(s),\qquad
 G_{\omega\eta}=\widehat P(\omega-\eta).
\]
The averaged channel and its ideal value are respectively
\begin{equation}\label{eq:gram}
 \Phi_G(X)=\sum_{\omega,\eta}G_{\omega\eta}\Pi_\omega X\Pi_\eta,\qquad
 \mathcal D_k=\Phi_I.
\end{equation}
The second identity uses the multiset assumption. It follows by averaging the individual phase attached to each label.

\begin{theorem}\label{approx}
Assume distinct multiset sums at order $k$ and let $0<\delta\le\delta_k$. For $0<\eps<1$ there is a probability law on
\[
 \left[0,\frac{4\pi}{\delta}\left\lceil\log_3(1/\eps)\right\rceil\right]
\]
with $(1-\eps)I\preceq G\preceq(1+\eps)I$. Every unnormalized positive output obeys the same relative bounds, including a fixed transcript of at most $k$ forward uses with time-independent interventions and arbitrary ancillary systems.
\end{theorem}
\begin{proof}\phantomsection\label{pf:approx}
Use the triangular density $p_R(s)=(1-|s|/R)_+/R$ on $[-R,R]$. Its transform is $(\sin(Ru/2)/(Ru/2))^2$, interpreted by continuity at zero. On any set with spacing at least $\delta$, the absolute off-diagonal row sums are bounded by
\begin{equation}\label{eq:rows}
 2\sum_{j\ge1}\frac{4}{R^2 j^2\delta^2}
 =\frac{4\pi^2}{3R^2\delta^2},
\end{equation}
since the $j$th point in either direction has distance at least $j\delta$. At $R=2\pi/\delta$ the bound is $1/3$.

Take the sum of $m=\lceil\log_3(1/\eps)\rceil$ independent draws and use that single total time for every call. The transform is raised to the $m$th power, so each row sum away from the diagonal is at most $3^{-m}$. Symmetry yields the operator norm estimate on $G-I$. Translating by $mR$ conjugates $G$ by a diagonal unitary and gives the stated support.

The map $G\mapsto\Phi_G$ sends a positive matrix to a completely positive map, by decomposing the matrix into positive rank-one summands. Apply this to the two differences in the order bounds. For a fixed adaptive transcript, expand any one Kraus path as $\sum_\omega e^{is\omega}A_\omega$. Its averaged output has the form \eqref{eq:gram} with $A_\omega$ and $A_\eta^\dagger$ in place of the projections. Summing paths preserves the order. The controls can use the previous record but have no other access to $s$. Fewer calls are covered by padding both lists with the same energies, which embeds the frequency set by translation.
\end{proof}

For a further common positive filter the order bounds persist, and a record of zero ideal mass retains zero mass. When the mass is positive, the normalized states have trace distance at most
\[
 \frac{\sqrt{1+\eps}-\sqrt{1-\eps}}{\sqrt{1+\eps}+\sqrt{1-\eps}}.
\]
Indeed the projective distance is at most $\log((1+\eps)/(1-\eps))$ and is unchanged by separate normalization. Apply \cite[Proposition~7]{RKW}. This estimate is independent of the record probability.

\section{A positive density with prescribed zeros}

The approximation just proved controls the transform on the differences of energies. To impose zeros on them simultaneously, we use the spacing of the differences themselves.

\begin{theorem}\label{compact}
Assume distinct sums through order $2k$. Put $\Gamma=\Omega_k-\Omega_k$ as a set and $R=2\pi/\delta_{2k}$. A probability density on $[-R,R]$ between $\tfrac12p_R$ and $\tfrac32p_R$ realizes $\mathcal D_k$. A discrete law on at most $|\Gamma|$ times in the same interval does so as well. Both laws can be translated to $[0,2R]$.
\end{theorem}
\begin{proof}\phantomsection\label{pf:compact}
Subtracting two different elements of $\Gamma$ gives a nonzero difference of $2k$-term sums. Hence $\Gamma$ has spacing at least $\delta_{2k}$. Form the matrix
$G_{\eta\gamma}=\widehat p_R(\eta-\gamma)$ on this set. By \eqref{eq:rows} its induced column norm satisfies $\|G-I\|_1\le1/3$. For $e_0$ supported at zero, let $a=G^{-1}e_0$. The inverse series gives $\|a-e_0\|_1\le1/2$. The matrix is real and invariant under simultaneous negation of the frequencies. Thus $a$ is real and even.

Define
\begin{equation}\label{eq:law}
 w(s)=p_R(s)\sum_{\gamma\in\Gamma}a_\gamma e^{-i\gamma s}.
\end{equation}
The multiplier is real and lies between $1/2$ and $3/2$. For each $\eta\in\Gamma$,
\[
 \int w(s)e^{i\eta s}\,ds=(Ga)_\eta=\1_{\eta=0}.
\]
The zero coordinate proves normalization. All other coordinates prove the required cancellation. Translating the time changes neither property.

For the discrete claim, keep the cosine and sine of one frequency from each nonzero opposite pair in $\Gamma$. This real vector has dimension $|\Gamma|-1$. Its mean is zero and its range on the interval is compact. By Carath\'eodory's theorem the mean is a convex combination of at most $|\Gamma|$ vectors.
\end{proof}

\section{A spectrum for several orders}

The following construction uses graded power sums. The general problem of keeping multiset sums distinct is the Sidon set problem of order $h$, for which we refer to \cite{Nat}. Here the spacing at order $k$ must depend on $k$ even when the designed order is much larger.

\begin{lemma}\label{digits}
Fix $h=2K$, choose a prime $\max(d,h)<p\le2\max(d,h)$ and set $M=4hp$. For $0\le x<d$ put
\[
 a_x=\sum_{j=1}^h [x^j]_p M^{h-j},\qquad
 E_x=\frac{a_x+e_x}{M^h},\qquad 0\le e_x\le\frac1{8h},
\]
where $[\,\cdot\,]_p$ is the least nonnegative residue. Then $0\le E_x<1$, and
$\delta_k\ge 1/(2M^k)$ with distinct multiset sums for $1\le k\le h$.
\end{lemma}
\begin{proof}
Bertrand's postulate ensures a choice of $p$. The upper bound on an energy follows from $a_x\le(p-1)(M^h-1)/(M-1)$. If two $k$-multisets have identical first $k$ power sums in $\mathbb F_p$, Newton's identities identify their monic polynomials because $k<p$. Distinct labels stay distinct in the field. Therefore different multisets differ at a digit $j\le k$.

At the first different integer digit sum the leading contribution has magnitude at least $M^{h-j}$. All subsequent digits contribute at most $k(p-1)M^{h-j}/(M-1)<M^{h-j}/4$. Perturbing the two sums changes their difference by at most $k/(8h)$. Division by $M^h$ proves the claim.
\end{proof}

\subsection{A Lucas spectrum}
Let $b_x=M^h+a_x$, $\phi=(1+\sqrt5)/2$, and $L_j$ be the Lucas numbers. Take
\[
 E_x=\frac{\log L_{2b_x}}{2M^h\log\phi}-1.
\]
Binet's identity gives $e_x=\log(1+\phi^{-4b_x})/(2\log\phi)$ in Lemma~\ref{digits}. Since $b_x\ge4h$, $\phi^4>4$ and $2\log\phi>1/2$, this perturbation is below $1/(8h)$.

For the largest index occurring with nonzero exponent in a multiplicative relation, a primitive prime divisor of $F_{4b_x}=F_{2b_x}L_{2b_x}$ divides the Lucas term and none of the earlier Lucas terms. Such a prime exists by Carmichael's theorem \cite[Theorem~2.4]{Pong}, since $4b_x>12$. Thus the logarithms are rationally independent. In an equality of equal-length sums the common scale and shift cancel. This proves distinctness also above order $h$.

\subsection{An alternative with logarithmic parameters}
For $d=2^q$ identify $x$ with its bit set $J(x)$. Suppose $\lambda_1,\ldots,\lambda_q$ are positive algebraically independent real numbers. One may, for instance, use logarithms of distinct primes under Schanuel's rank hypothesis \cite{Sch}, since their exponentials are algebraic and unique factorization gives rational linear independence. More generally the same implication holds for logarithms of multiplicatively independent positive algebraic numbers greater than one.

Put
\[
 e_x=\frac1{8h}\prod_{j\in J(x)}\frac{\lambda_j}{1+\lambda_j}.
\]
Rational inversion preserves algebraic independence. Equality of two sums of the same length would give a rational linear combination of the squarefree monomials equal to a rational constant. All nonconstant coefficients vanish, and equality of the lengths forces the coefficient for the empty set to vanish as well. Only this all-order conclusion uses independence. The finite spacing estimate follows already from the perturbation range.

\begin{proof}[Upper bounds in Theorem~\ref{main}]\phantomsection\label{pf:main}
For fixed $K$ we have $M=O_K(d)$. Insert the spacings from Lemma~\ref{digits} at orders $k$ and $2k$ into Theorems~\ref{approx} and~\ref{compact}. The Lucas spectrum gives the asserted unconditional family. The indices are described in $O(h\log M)$ bits each. The implementation cost of the real energies is separate from the interval length.
\end{proof}

\section{Lower bounds for the time window}

\begin{theorem}\label{lower}
For bandwidth at most one, a law supported on an interval of length $L$ that realizes the relative bound at order $k$ satisfies
\[
 L\ge \frac{2\arccos\eps}{k}\left(\binom{d+k-1}k-1\right)
\]
when the $k$-sums are distinct. If sums are distinct through order $2k$, equality of the channels requires
\[
 L\ge\frac{\log2}{k}\binom dk\binom{d-k}k\qquad(d\ge2k).
\]
\end{theorem}
\begin{proof}\phantomsection\label{pf:lower}
The $N_k$ frequencies occupy an interval of length at most $k$. Two are at distance $\delta\le k/(N_k-1)$. Prepare an equal superposition of the two corresponding basis tuples and project onto another such superposition with phase chosen to maximize interference. Its ideal probability is $1/2$ and its excess is $|\widehat P(\delta)|/2$. Hence $|\widehat P(\delta)|\le\eps$. Center the interval. If $L\delta<2\arccos\eps$ the real part of the centered transform is greater than $\eps$.

For equality, take all ordered pairs of disjoint $k$-subsets of labels. Their frequency differences are nonzero and pairwise distinct. Indeed equality of two differences identifies the signed incidence vectors by uniqueness at order $2k$, and disjointness identifies the ordered pair. This gives $m=\binom dk\binom{d-k}k$ required zeros of magnitude at most $k$.

The characteristic function $f$ of the centered law is entire, with $f(0)=1$ and $|f(z)|\le e^{L|\operatorname{Im}z|/2}$. Divide it by the product of the disk factors
\[
 \frac{2k(z-\alpha)}{4k^2-\bar\alpha z}
\]
over the $m$ zeros $\alpha$. The quotient is analytic in the disk after removal of its singularities, and each factor has modulus one on $|z|=2k$. The modulus of the quotient at zero is at least $2^m$. The maximum principle yields $2^m\le e^{kL}$.
\end{proof}

For fixed $k$ these bounds have orders $d^k$ and $d^{2k}$ respectively, completing Theorem~\ref{main}. The second comparison uses distinctness at twice the order. When differences coincide, the number of required zeros can be smaller.

\section{Four energies and a question about accuracy}

For illustration take the logarithms of $L_8,L_{10},L_{18},L_{58}$, translate the least energy to zero and rescale to bandwidth one. There are ten second-order sums and 55 distinct differences. Enumerating integer multiplicity vectors before evaluating frequencies gave $\delta_2$ and $\delta_4$ both approximately $0.03998467272$. At $R=2\pi/\delta_4\approx157.13985$, the linear system of \eqref{eq:law} gave
\[
 \|a-e_0\|_1\simeq7.52437\cdot10^{-6},\qquad
 \|Ga-e_0\|_\infty\simeq2.22\cdot10^{-16}.
\]
The triangular Gram error on the ten frequencies at $2\pi/\delta_2$ had operator norm approximately $1.19783\cdot10^{-6}$. These values are double-precision comparisons.

\begin{question}
For fixed $k$, what is the sharp dependence on $d$ and $\eps$ of the least window guaranteeing relative error $\eps$ in the worst case over spectra in $[0,1]$ with $\delta_k\ge c_k d^{-k}$ and $\delta_{2k}\ge c_{2k}d^{-2k}$, for fixed sufficiently small positive constants $c_k,c_{2k}$?
\end{question}
The two constructions give the smaller of the orders $d^k\log(2/\eps)$ and $d^{2k}$. The nearest pair controls fixed accuracy, while distinct transform zeros control equality. Their interaction when $\eps$ tends to zero remains to be determined.

\bibliographystyle{amsplain}
\bibliography{03-Finite-time-diagonal-designs}
\end{document}